\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[width=155mm,top=27mm,bottom=27mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{xcolor}
\definecolor{refblue}{HTML}{174D77}
\definecolor{headgray}{HTML}{506477}
\usepackage[colorlinks=true,linkcolor=refblue,citecolor=refblue,urlcolor=refblue,
 bookmarksnumbered=true,bookmarksdepth=2,pdfdisplaydoctitle=true,
 pdftitle={Effective classification of simultaneous Galois images and elliptic torsion in prescribed degree},
 pdfauthor={Ziqian Wang},pdflang={en}]{hyperref}
\DeclareFontFamily{U}{shacyr}{}
\DeclareFontShape{U}{shacyr}{m}{n}{<->wncyr10}{}
\DeclareSymbolFont{shasymbols}{U}{shacyr}{m}{n}
\DeclareMathSymbol{\Sha}{\mathord}{shasymbols}{"58}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\A}{\mathbb A}

\newcommand{\kb}{\overline{k}}

\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Sel}{Sel}

\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\disc}{disc}
\newcommand{\tors}{\mathrm{tors}}

\newcommand{\OAI}[2]{\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/#1/build/main.tex}{#2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newtheorem*{external}{External inputs}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\makeatletter
\def\ps@paper{\def\@oddhead{\normalfont\small\color{headgray}
  Simultaneous Galois images and elliptic torsion\hfil\thepage}
 \let\@evenhead\@oddhead\def\@oddfoot{}\let\@evenfoot\@oddfoot}
\makeatother
\begin{document}
\begin{center}
{\small\scshape\color{headgray} Mazur's Program B at finitely many primes\par}
\vspace{7pt}
{\LARGE\bfseries Effective classification of simultaneous\\[3pt]
 Galois images and elliptic torsion\\[3pt] in prescribed degree\par}
\vspace{9pt}
{\small \href{https://orcid.org/0009-0008-0082-2502}{Ziqian Wang}\enspace\textperiodcentered\enspace Xiamen University\enspace\textperiodcentered\enspace 20 December 2026}
\end{center}
\thispagestyle{plain}
\begin{abstract}
Fix a number field \(k\) and an integer \(d\geq1\). We give an
algorithm to classify, up to conjugacy, the simultaneous \(S\)-adic
images of non-CM elliptic curves over all extensions of \(k\) of
degree exactly \(d\), for any given finite set of primes \(S\).
For arbitrary elliptic curves we compute the exact images at any
given finite level and all possible full torsion subgroups. For each
output we determine whether infinitely many geometric \(j\)-invariants
occur, listing them all in the finite case. The arithmetic inputs
are the number-field finiteness theorem for Tate--Shafarevich groups
and the effective truncated Vojta inequality from two recent
preprints of OpenAI. We isolate the precise forms used. The main
reduction decides whether closed points of prescribed degree on a
curve can simultaneously avoid lifts over their residue fields to
finitely many covers. It also gives an algorithm for all isolated
closed points of a curve of arbitrary Mordell--Weil rank.
\end{abstract}
\begingroup\small\tableofcontents\endgroup

\section{Introduction and results}\label{sec:main}

For an elliptic curve over a number field, the existence of a
point of order \(n\) is a containment condition on the image of
Galois. Prescribing the entire torsion group also requires excluding
extra fixed vectors. This distinction persists for images themselves.
A point on the modular curve attached to a subgroup may have a much
smaller image. The problem we address is to carry out all the
exclusions while keeping the degree of the field of definition exact.

\subsection{Notation and arithmetic inputs}
Fix an algebraic closure \(\kb\) of a number field \(k\).
All fields \(F/k\) below are finite extensions in \(\kb\), and
\(G_F=\Gal(\kb/F)\). We count geometric isomorphism classes by
distinct \(j\)-values in \(\kb\). A finite Galois-stable list of
values may be returned as the union of root sets of irreducible
polynomials over \(k\). An output called a \emph{\(j\)-list} means
either the complete finite list, possibly empty, or a determination
that the set is infinite. For infinite sets we give a membership
test and a construction of witnesses in
Corollary~\ref{cor:pointwise}.

The proofs use the following two results in the versions stated in
the cited preprints. We make their role explicit so the conclusions
can equivalently be read as implications from (S) and (V).

\begin{external}
\begin{itemize}
\item[\textup{(S)}] For every number field \(L\) and abelian
variety \(A/L\), the group \(\Sha(A/L)\) is finite
\cite[Theorem~1.1]{OAI-Sha}. Only finiteness of the \(2\)-primary
part is needed.
\item[\textup{(V)}] Let \(Y/L\) be smooth, projective and integral
of positive dimension with big canonical bundle. For a supplied
presentation of a height \(h_{K_Y}\) as a difference of projective
heights of generating systems, and an arbitrary integer \(c\), one
can compute a proper closed subset \(Z\subsetneq Y\) over \(L\)
such that for all \(y\in Y(L)\setminus Z\),
\begin{equation}\label{eq:V}
 \tfrac12 h_{K_Y}(y)\ \leq\
 \frac{\log|\disc L|}{[L:\Q]}+c .
\end{equation}
This is \cite[Theorem~A]{OAI-Vojta} with empty boundary, degree
bound one, big bundle \(K_Y\) with the same height on both sides,
and \(\epsilon=1/2\), using the prescribed-constant clause.
\end{itemize}
\end{external}

We use ordinary Turing computability on finite presentations. The
bounds implicit in the proofs need not lead to feasible enumerations.
All statements asserting algorithms below are made with these
arithmetic inputs. No analytic rank or leading-coefficient formula
is required.

\subsection{The classification problems}
Let \(S\) be a finite nonempty set of rational primes. Put
\[
 G_S=\prod_{\ell\in S}\GL_2(\Z_\ell),\qquad
 G(N)=\GL_2(\Z/N\Z).
\]
Take \(G(1)\) to be trivial. Write \(\rho_{E,S}\) for the action
of \(G_F\) on the product of the indicated Tate modules and
\(\rho_{E,N}\) for its action on \(E[N]\). We take images up to
conjugation in the corresponding ambient group. For an integer
\(M\) supported on \(S\), write \(\pi_M:G_S\to G(M)\) for
reduction. A presentation of an open subgroup of \(G_S\) consists
of \(M\) and a subgroup \(J\le G(M)\) giving the inverse image
\(\pi_M^{-1}(J)\).

\begin{theorem}[Simultaneous images]\label{thm:joint}
Given \(k,d,S\) with \(d\ge1\), one can compute a common level
and the complete finite list of conjugacy classes
\[
 \big\{[\,\rho_{E,S}(G_F)\,] : [F:k]=d,\ E/F
       \text{ an elliptic curve without complex multiplication}\big\}.
\]
The algorithm gives a presentation and a \(j\)-list for each class.
It also computes the least common level in the divisibility order
and the largest index of a realized image in \(G_S\).
\end{theorem}

\begin{theorem}[Finite images]\label{thm:finite}
Given \(k,d,N\) with \(d,N\ge1\), one can determine exactly the
conjugacy classes of \(\rho_{E,N}(G_F)\) for \([F:k]=d\), and
their \(j\)-lists. One may allow all elliptic curves or restrict to
non-CM curves. Moreover, for fixed \(k,N\) and a specified subgroup,
both the set of degrees of realization and the set of degrees of
realization with infinitely many \(j\)-values are effectively
eventually periodic, in either version.
\end{theorem}

\begin{theorem}[Full torsion]\label{thm:torsion}
Given \(k,d\) with \(d\ge1\), one can compute both
\[
\begin{aligned}
 \Phi_k(d)&=\{[E(F)_{\tors}]:[F:k]=d,\ E/F\text{ an elliptic curve}\},\\
 \Phi_k^\infty(d)&=\{T\in\Phi_k(d): T\text{ occurs for infinitely
                         many distinct }j\text{-values}\}.
\end{aligned}
\]
The brackets here denote abstract group isomorphism classes. For
each \(T\) in the difference, the algorithm lists all its \(j\)-values.
The same outputs are computable with a non-CM restriction. In that
case one may additionally prescribe a simultaneous \(S\)-adic
image by its finite presentation.
\end{theorem}

All three classifications can also be carried out with the extra
condition \(F=k(j(E))\). This requires controlling possible drops
in the degree of the image of a closed point, as explained in
Section~\ref{sec:spec}.

For \(k=\Q\), the third theorem gives a uniform algorithm for the
usual sets \(\Phi(d)\) and \(\Phi^\infty(d)\). The first theorem
allows the set \(S\) to be part of the input. It concerns the
joint image, including relations among its projections. When
\(S=\varnothing\) the only image is trivial and infinitely many
non-CM \(j\)-values occur. We do not make an assertion about the
classification of complete adelic images at all primes at once.

\subsection{Background and method}
Mazur's Program B asks for curves with prescribed restrictions on
their torsion representations \cite{MazurB}. For the single-prime
problem over \(\Q\), see Rouse, Sutherland and Zureick-Brown
\cite{RSZB}. The existence of a simultaneous level bounded in terms
of \(S\) and the absolute field degree is already known by
Bourdon, Ejder, Liu, Odumodu and Viray
\cite[Proposition~6.1(1)]{BELOV}. Our use of that theorem is
qualitative. The algorithm discovers a level at which it can stop,
and determines which subgroups at that level occur exactly.
For torsion we use the uniform bounds of Merel and Parent
\cite{Merel,Parent}. For comparison with actual tables and
calculations on individual modular curves see
\cite{Najman10,NajmanPoints}. An algorithm whose input includes
a particular elliptic curve, as in \cite{GJN}, addresses a
different quantifier on the curve.

The main intermediate result is Theorem~\ref{thm:avoid}. On a
curve it decides whether closed points of degree \(e\) avoid all
lifts to a given list of finite \'etale covers over their own
residue fields. If there are only finitely many it finds them all.
In a rigid complete linear system, equal effective classes have
equal representatives. This turns the lifting question into exact
membership in a pushforward of divisor classes. In a moving system,
one simultaneous application of Hilbert irreducibility produces
infinitely many points when the system is base-point-free. The
source curves of the covers may have larger constant fields.

Section~\ref{sec:arithmetic} gives the arithmetic algorithms needed
to treat the rigid case. Related effective coset results are stated
in \cite[Proposition~3.10]{GoelDM} and \cite[Section~4.1]{GoelML}.
We give the short abelian-variety reduction with the precise inputs
above, including computation of the entire ambient group.
Section~\ref{sec:covers} also treats isolated closed points.
Section~\ref{sec:spec} converts the lifting test into an exact
specialization criterion. Sections~\ref{sec:finite}--\ref{sec:tors}
apply it to twists, finite images, simultaneous images and torsion.
Goel \cite[Theorems~1 and~4A]{GoelB} gives effective uniform
bounds in the adelic setting and a high-gonality enumeration
result. Our question is exact realization, including the signs and
relations among the specified primes. The finite-level procedure
handles the positive-rank and
low-gonality cases as well as finite exceptional loci.

\section{Arithmetic on abelian varieties}\label{sec:arithmetic}

We describe the consequences of (S) and (V) needed on Jacobians.
A coset description will include coordinates in the full group
of rational points.

\subsection{Conventions on algorithms}
A number field is given by equations, with embeddings specified
in a tower. We use standard algorithms for factoring, field
arithmetic, prime ideals and linear algebra over number fields
and over \(\Z\). Varieties and morphisms are given on finitely
many charts by equations and regular maps. Geometric tests refer
to an algebraic closure and we use reduced closed sets unless
otherwise indicated.

We recall details of effectivity to clarify the searches below.
Gr\"obner bases, primary decomposition and elimination give
constructible images, closures, geometric components and fields
of definition, see e.g.\ \cite{GP,PTvL}. To stratify a map by
fibre dimension on affine charts, compute a Gr\"obner basis over
the generic point of each irreducible base, invert the finitely
many coefficients needed for that computation and its identities,
and repeat on the closed complement. This terminates by Noetherian
induction. Take the maximum over fibre charts. Global sections of
coherent sheaves on projective schemes can be computed by graded
module algorithms \cite{EFS}. We use arithmetic of divisors on
smooth curves, including computation of Riemann--Roch spaces by
global sections. Smooth projective models of curves are obtained
by normalization of a projective closure. Alternatively one can
enumerate such models with mutually inverse rational maps, using
extension of rational maps from smooth curves to proper varieties.
For a smooth open curve its boundary is then found by elimination.

Two further searches are convenient. For a geometrically integral
projective variety in characteristic zero, find a smooth projective
resolution by enumerating projective models, morphisms and inverses
on dense open sets. Resolution of singularities guarantees success.
For an abelian subvariety \(B\subseteq A\) over the ground field,
find a quotient \(q:A\to A/B\) by enumerating smooth geometrically
integral projective groups with identity, multiplication and
inverse, and surjective homomorphisms from \(A\) with geometric
kernel \(B\). Test regularity on a finite cover, the identities,
surjectivity and kernel by elimination. Existence of the abelian
variety quotient guarantees success. The kernel test suffices
since group schemes of finite type over a characteristic-zero
field are smooth.

\subsection{A full presentation of the rational points}

\begin{lemma}\label{lem:mw}
Under \textup{(S)}, for an abelian variety \(A/L\) over a number
field one can compute a finite presentation of \(A(L)\) with explicit
points as generators. Coordinates of a given point and the maps on
rational points induced by homomorphisms or field extensions are
computable.
\end{lemma}

\begin{proof}
The zero-dimensional case is immediate. Use the effective
Selmer-group theorem \cite[Section~9, Theorem~2]{PoonenMW} to
compute \(\Sel_{2^r}(A/L)\) for successive \(r\geq1\). Inside
\(\Sel_2(A/L)\) form their images under multiplication by \(2^{r-1}\)
on the coefficient modules. Use the cocycle representatives in
the unramified cohomology computation of that theorem.
To compute these maps and Kummer classes
of specified points, solve finite division equations, represent
cocycles on a common finite Galois extension and test equality
modulo coboundaries there. Inflation from a splitting field through
which the cocycles factor is injective in degree one. By the
stabilization in finite descent of \cite[Corollary~30.1]{OAI-Sha},
these images eventually equal the Kummer image of \(A(L)/2A(L)\)
under (S). Indeed their images in \(\Sha(A/L)[2]\) are
\((2^{r-1}\Sha(A/L))[2]\), and each contains the Kummer image.

In parallel enumerate \(A(L)\) and accumulate its Kummer classes.
Stop when the subgroup generated by the classes found equals one
of the upper images. This equality certifies the entire quotient,
and finiteness of the quotient and stabilization ensure termination.
Keep actual representatives \(R\) by taking sums of the points found.

To pass to generators, embed \(A\) by an embedding and its composite
with inversion, followed by Segre. The associated very ample bundle
is symmetric. Use absolute logarithmic projective height \(h\).
We can compute nonnegative integer constants with
\begin{align}
  h(2Q)&\geq 4h(Q)-c_1,\label{eq:dup}\\
  h(P-R')+h(P+R')&\leq 2h(P)+2h(R')+c_2.\label{eq:para}
\end{align}
Indeed, the pullbacks of the hyperplane bundles under duplication
and under the pair of sum and difference maps followed by Segre
are the fourth power on \(A\) and the second power on the Segre
embedding of \(A\times A\). These are the symmetric-bundle
identities from the theorem of the cube \cite{Mumford}.

Here is an effective bound on \(|h(f(x))-a h(x)|\) for a morphism
\(f:X\to\PP^s\) on an embedded projective variety satisfying
\(f^*\OO(1)\simeq\OO_X(a)\), \(a>0\). Compose with the full
Veronese of degree \(m\). For large \(m\), Serre vanishing gives
ambient forms \(F_i\) of degree \(ma\) defining this composite
on \(X\). Enumerate \(m\) and forms in parallel, testing equality
and absence of common zeros. The homogeneous Nullstellensatz gives
identities, found by linear algebra, of the form
\[
   X_j^t=\sum_i G_{ji}F_i\pmod {I_X}
\]
with \(G_{ji}\) of degree \(t-ma\), after increasing \(t\).
At each place the maximum norm of the \(F_i(x)\) is bounded above
by a constant times \(\|x\|^{ma}\), and the identities bound it
below by a positive constant times the same quantity. Use maximum
coefficient norms at finite places and sums of absolute values
at infinite places, enlarged to at least one. The same estimates
for the \(G_{ji}\), accounting for the sum over \(i\), give
reciprocal lower constants. Outside a computable finite set all
constants can be taken equal to one. Sum logarithms with normalized
local weights and divide by \(m\). Segre heights add, giving
\eqref{eq:dup} and \eqref{eq:para}.

For \(P=R'+2Q\), \(R'\in R\), these inequalities and
nonnegativity give
\[
 h(Q)\leq \tfrac12 h(P)+C,\qquad
 4C\geq c_1+c_2+2\max_{R'\in R} h(R').
\]
Choose an integer upper bound for \(C\). For \(h(P)>2C+2\) the
height decreases by more than one. Adjoin to \(R\) a finite list
containing all points of height at most \(2C+2\). Normalize a
nonzero projective coordinate to one. Each ratio has height at
most \(2C+2\) and degree at most \([L:\Q]\). Its primitive minimal
polynomial of degree \(b\) has coefficients bounded by
\(2^b\exp(b(2C+2))\), by the elementary symmetric function bound
in terms of its Mahler measure. Round up with slack and test the
resulting tuples over \(L\) on \(A\). Descent proves generation.

The orders of \(A(L)[2]\) and \(A(L)/2A(L)\) give the rank by
Mordell--Weil and the structure theorem. Compute the torsion order
by finding two primes of good reduction of distinct residue
characteristics. Such primes are found by spreading out the
equations and group law and testing smooth proper group fibres.
The product of the two finite group orders annihilates torsion,
by injectivity of reduction on torsion of order prime to the
residue characteristic. Solve the division equations for that
product over \(L\). Finally enumerate true relations on the
generators until the presented group has the correct rank and
torsion order, using Smith normal form. A surjection of finitely
generated abelian groups of equal rank has finite kernel, and
equality of torsion orders forces this kernel to vanish. Finitely
many relations suffice, so this terminates. Coordinates are obtained
by enumerating words, also for images of generators.
\end{proof}

\subsection{Cosets and constructible tests}

\begin{theorem}\label{thm:cosets}
Assume \textup{(S)} and \textup{(V)}. Given a closed subvariety
\(X\) of an abelian variety \(A/L\), one can compute \(X(L)\) as
a finite union of cosets of finitely generated subgroups of
\(A(L)\). For constructible subsets one can compute a Presburger
formula in the coordinates of Lemma~\ref{lem:mw}.
\end{theorem}

\begin{proof}
Proceed by dimension. Zero-dimensional schemes are handled by
factoring. Split into geometric irreducible components. An
\(L\)-point on a component which is not invariant belongs to the
intersection of all its conjugates, a proper closed subset of
that component defined over \(L\). This reduces to the geometrically
integral case and to smaller dimensions.

Compute \(B=\Stab_A(X)^0\) by testing \(a+X=X\) geometrically
and taking the identity component of this closed subgroup. With
\(q:A\to A/B\) as above put \(V=q(X)\). Then \(X=q^{-1}(V)\)
as closed sets, since \(X\) is stable under \(B\). The stabilizer
of \(V\) is finite, since its preimage is the stabilizer of \(X\).
If \(V\) is a point it is rational, and the fibre on \(L\)-points
is obtained by solving a linear equation in the two computed
Mordell--Weil groups. It is empty or a single coset.

Suppose \(\dim V=b>0\). By the structure theorem for subvarieties
of abelian varieties \cite[Chapter~IV, Theorem~10.9]{Ueno},
a smooth projective resolution \(p:Y\to V\) is of general type.
One may apply this over \(\mathbb C\), since dimensions of spaces
of pluricanonical sections commute with field extension. The
composite \(Y\to A/B\) has generic differential of rank \(b\).
Invariant differentials on \(A/B\) span its cotangent spaces, so
some wedge of \(b\) pullbacks supplies a nonzero regular section
\(s\) of \(K_Y\) over \(L\). One can also find it by computing
global sections.

Choose a sufficiently high very ample power \(H\) such that
\(K_Y\otimes H\) is generated, testing successive powers. Choose
generators \(t_i\) of \(H\) and generators of \(K_Y\otimes H\)
including all \(s t_i\). For the difference of these heights
we have
\[
 h_{K_Y}(y)\geq0\qquad(y\notin\operatorname{div}(s)).
\]
Indeed the sublist has the height of the \(t_i(y)\), and adjoining
coordinates cannot decrease projective height. Apply (V) to this
presentation with \(c=-|\disc L|-1\). Take the archimedean
places for the set of places and the empty subscheme on a
projective closure over the integers of \(L\) for the boundary.
The right side of \eqref{eq:V}
is negative. Thus \(Y(L)\) lies in the computed proper closed set
\(Z\cup\operatorname{div}(s)\). On the open locus of a birational
inverse, rational points of \(V\) lift to \(Y(L)\). Add the
complement of this open to the image of the last closed set.
The result is closed by properness, has smaller dimension than
\(V\), and contains \(V(L)\). Its inverse image in \(X\) is a
proper closed subset containing \(X(L)\), completing the induction.

A coset is described by integer linear equations with existential
integer coefficients and congruences for torsion. Boolean operations
give the claimed formulas for constructible sets. We use decidability
of Presburger arithmetic \cite{Presburger}, including quantification
over coordinates, throughout.
\end{proof}

\section{Closed points with no lift over the residue field}
\label{sec:covers}

Let \(k\) be a number field. A closed point \(x\) of a \(k\)-curve has
degree \(\deg_k(x)=[\kappa(x):k]\). For a finite map \(V\to U\), a
\emph{lift over the residue field} of \(x\in U\) is a
\(\kappa(x)\)-point of \(V_x\). Equivalently there is a closed point
\(y\) over \(x\) with \([\kappa(y):\kappa(x)]=1\).

\begin{theorem}\label{thm:avoid}
Given a smooth integral separated curve \(U\) of finite type over
\(k\), a finite list of finite \'etale maps \(V_i\to U\), and a
positive integer \(e\), consider the closed points \(x\in U\) of
degree exactly \(e\) having no lift over the residue field to any
\(V_i\). There is an algorithm that either returns the complete
finite list of these points, possibly empty, or reports that there
are infinitely many. Neither geometric integrality of \(U\) nor
connectedness of the covers is required.
\end{theorem}

We first compute sets of divisor classes. The distinction between a
point of a Picard scheme and a class represented by a divisor over
the ground field will matter even for curves of genus zero.

\subsection{Actual effective divisors}

We use the divisor-class framework of \cite[Sections~3--5]{VirayVogt},
including the distinction between rational classes and rational
divisors. For now let \(C/k\) be a smooth projective geometrically integral
curve of genus \(g\), and let \(J=\Pic^0_{C/k}\). Write
\[
 a_j:\operatorname{Sym}^j C\longrightarrow \Pic^j_{C/k},
 \qquad W_j(C)=\im a_j,\qquad
 S_j(C/k)=a_j\big((\operatorname{Sym}^j C)(k)\big).
\]
We use reduced structures on images. Thus \(S_j(C/k)\subseteq
W_j(C)(k)\). For a geometric class \(\lambda\), write \(h^0(\lambda)\)
for the dimension of its space of sections over an algebraic closure.
The geometric fibre of \(a_j\) at a class in its image is the
complete linear system of dimension \(h^0(\lambda)-1\).

\begin{lemma}\label{lem:effective-classes}
For each \(j\geq 1\), both \(W_j(C)(k)\) and \(S_j(C/k)\) can be
computed as finite unions of translates of finitely generated
subgroups of \(J(k)\). On these sets conditions prescribing \(h^0\)
or requiring freedom from geometric base points are effectively
expressible in Presburger arithmetic. One can recover a representative
effective \(k\)-divisor of any specified member of \(S_j(C/k)\).
\end{lemma}

\begin{proof}
Choose a finite Galois extension \(L/k\) with \(P\in C(L)\), for
instance by taking a normal closure of the residue field of a closed
point. Use \(\lambda\mapsto\lambda-j[P]\) to work inside \(J(L)\).
Use the same \(L,P\) for all degrees needed on the curve.
Here and below integer coordinates for a finitely generated abelian
group include coordinates modulo the orders of its cyclic torsion
factors.

We spell out the effective geometry used in these coordinates. By
\cite[Corollary~6.9 and Theorems~6.10, 6.16]{KweonVenkatesh} one
can compute the Picard scheme of numerically trivial classes and its
group law, as well as the graph of the divisor-class map for divisors
numerically equivalent to a sufficiently large multiple \(mH\) of a
hyperplane divisor. On a curve numerical equivalence is equality of
degree, so the former scheme is \(J\). Take \(m\) large enough also
that \(m\deg H-j\geq 2g\). Over \(L\) find an effective divisor
\(D_0\) in \(|mH-jP|\) by Riemann--Roch. Sending \(D\) to
\(D+D_0\), applying the computed map and translating by \(-[mH]\)
computes the graph of \(D\mapsto [D-jP]\). Addition of effective
divisors here can be performed by multiplying their invertible
ideal sheaves, using the identification of the symmetric power of a
smooth curve with its Hilbert scheme of points. In particular all
the required images and fibres can be computed by elimination.

By Theorem~\ref{thm:cosets} over \(L\) we obtain the translated
\(W_j(C)(L)\) as a finite union of cosets. An element \(u\) in these
coordinates comes from \(W_j(C)(k)\) precisely when
\[
   u=\sigma u+j[\sigma P-P]\qquad(\sigma\in\Gal(L/k)).
\]
The matrices for Galois action are found by applying each \(\sigma\)
to generators and expressing the results in the computed group.
Solving these affine equations on each coset gives the first
assertion for \(W_j(C)(k)\), with direction groups in
\(J(L)^{\Gal(L/k)}=J(k)\). Membership and linear operations in the
chosen presentation are effective. In particular, to write a known
point in generators one may enumerate words until equality holds.

Set \(n=[L:k]\). Every element of \(nJ(k)\) is represented by an
actual line bundle on \(C\). Indeed, after base change to \(L\), a
point of \(J(k)\) is represented by a line bundle since \(C(L)\)
is nonempty. Its norm along \(C_L\to C\) represents the multiple by
\(n\). Thus two classes of \(W_j(C)(k)\) whose difference belongs to
\(nJ(k)\) either both descend to line bundles on \(C\) or both fail
to do so. In the former case both have nonzero sections over \(k\)
by base change for global sections. To test descent it suffices to
split each computed coset into finitely many cosets modulo \(n\)
times its own direction group and test a representative of each.

For a representative \(\lambda\), the fibre \(a_j^{-1}(\lambda)\)
is a \(k\)-form of a projective space. Its equations over \(L\) in
the symmetric power descend effectively to \(k\), for example by
taking traces of generators of its invariant homogeneous ideal
multiplied by the elements of a \(k\)-basis of \(L\). The trace
pairing recovers the original ideal after extension of scalars.
The fibre has a \(k\)-point precisely when \(\lambda\in S_j(C/k)\).
Search simultaneously for a \(k\)-point and for a place without a
local point. Real solubility is decidable by real quantifier
elimination. At a finite place lack of a point on a projective
scheme with integral equations is witnessed by the absence of a
primitive solution modulo some power of the maximal ideal, by
compactness. Dovetail these tests over all places and all powers.
The Brauer--Hasse--Noether theorem applied to the Severi--Brauer
fibre guarantees termination. A point found in the positive case
gives an effective divisor. The same search recovers a divisor for
any class already known to belong to \(S_j(C/k)\).

Finally, fibre dimensions give the strata for \(h^0\), with value
zero off \(W_j(C)\). On a positive stratum a geometric base point
exists precisely when there is a geometric \(z\in C\) with
\(h^0(\lambda-[z])=h^0(\lambda)\). For \(j=1\) use
\(W_0(C)=\{0\}\). Effective fibre-dimension stratification and
projection therefore give constructible conditions over \(L\).
Apply Theorem~\ref{thm:cosets} there and restrict to the computed
classes. This proves the lemma.
\end{proof}

\subsection{Pushforward from a curve with a larger constant field}

Let \(\pi:Y\to C\) be finite dominant, with \(Y\) normal and
integral. Write \(k_Y=H^0(Y,\OO_Y)\). This is the algebraic closure
of \(k\) in \(k(Y)\), a computable finite extension of degree \(f\).
As a \(k_Y\)-curve, \(Y\) is smooth projective and geometrically
integral. Define
\[
  T_e(\pi)=
  \big\{[\pi_*D'] : D'\text{ an effective divisor on }Y
                    \text{ over }k,\ \deg_k D'=e\big\}.
\]
If \(f\nmid e\) this set is empty. Otherwise it is the pushforward
of \(S_{e/f}(Y/k_Y)\), regarded as classes of divisors on the same
underlying scheme. Indeed every closed point of \(Y\) has
\(k\)-degree \(f\) times its \(k_Y\)-degree. Pushforward preserves
the \(k\)-degree and sends principal divisors to principal divisors
by the function-field norm.

Here is an explicit way to compute the pushforward on a coset of
the source. Push forward an effective representative of its origin.
For a generator of its direction group, take the difference of
effective representatives at the translated origin and at the
origin. Push forward this difference to compute the linear part.
All the required representatives exist by
Lemma~\ref{lem:effective-classes}. At a closed point the rule is
\[
    \pi_*y=[\kappa(y):\kappa(\pi(y))]\,\pi(y).
\]
This computation includes the norm from the larger constant field.
Consequently \(T_e(\pi)\) is effectively a finite union of cosets in
the same coordinates as \(S_e(C/k)\).

\subsection{Proof of the avoidance theorem}

\begin{proof}[Proof of Theorem~\ref{thm:avoid}]
Take the smooth projective completion \(C\) of \(U\). If its field
of constants is \(k_0\), regard \(C,U\) and the maps to \(U\) as
defined over \(k_0\) via their structure morphisms. This leaves all
residue fields and the lift condition unchanged. Return the empty
list if \([k_0:k]\nmid e\). Otherwise replace \(k\) by \(k_0\) and
\(e\) by \(e/[k_0:k]\). We may now suppose \(C\) geometrically
integral. Split the nonempty covers into their connected components
and normalize \(C\) in the corresponding function fields to obtain
finite maps \(\pi_i:Y_i\to C\) from normal integral curves. The
restriction over \(U\) recovers the original components. A map of
degree one is an isomorphism, in which case the answer is empty.
Assume from now on that all degrees are at least two.

\emph{Divisors in a zero-dimensional linear system.}
Use Lemma~\ref{lem:effective-classes} to select the classes
\(\lambda\in S_e(C/k)\) with \(h^0(\lambda)=1\). For such a class
there is exactly one effective divisor \(D\), even geometrically.
It is a prime divisor over \(k\) precisely when
\[
   \lambda\notin
   \bigcup_{a=1}^{e-1}\big(S_a(C/k)+S_{e-a}(C/k)\big).
\]
Indeed every nonprime effective divisor decomposes into two
nonzero effective \(k\)-divisors, including the case of a multiple
of one prime. Conversely such a sum representing \(\lambda\) must
equal \(D\) by uniqueness. Discard the finitely many classes of
degree-\(e\) closed points in \(C\setminus U\).

For the remaining prime divisors \(D=x\) the exact lift test is
\[
       x\text{ lifts to }Y_i\text{ over }\kappa(x)
       \quad\Longleftrightarrow\quad [x]\in T_e(\pi_i).
\]
A lift supplies a point of degree \(e\) with pushforward \(x\).
Conversely membership gives an effective \(D'\) with \(\pi_{i*}D'\)
linearly equivalent to \(x\). Uniqueness in \(|x|\) forces
\(\pi_{i*}D'=x\). Positivity of the pushforward multiplicities and
the coefficient one at \(x\) force \(D'\) to be a single closed
point of residue degree one above \(x\). This argument uses effective representatives over the ground field.

All these tests are Presburger conditions. In the common translated
coordinates the sum of two classes of degrees \(a\) and \(e-a\)
uses ordinary addition since the chosen origins add. Presburger
decision determines emptiness and finiteness, the latter by asking
whether all free coordinates are bounded in absolute value by a
single integer. In the finite case find a bound by increasing
search and enumerate the solutions. Recover the corresponding
closed points by the lemma.

\emph{Divisors in a positive-dimensional linear system.}
Test whether any \(\lambda\in S_e(C/k)\) has \(h^0(\lambda)\geq2\)
and is free of geometric base points. A system with a nonempty
fixed part cannot contain a prime \(k\)-divisor. Its complete fixed
part is Galois invariant and hence defined over \(k\), and its
degree is strictly less than \(e\) since the system moves.

If the test succeeds, choose a representative line bundle and a
nonzero \(k\)-section. A second \(k\)-section can be chosen avoiding
every geometric zero of the first, since the forbidden sections
form a finite union of proper linear subspaces over the infinite
field \(k\). This gives a morphism \(q:C\to\PP^1_k\) of degree
\(e\). Apply Hilbert irreducibility
\cite[Chapter~3, Theorem~3.4.1]{SerreHilbert} simultaneously to
\(q\) and all \(q\circ\pi_i\), excluding the branch values and the
images of \(C\setminus U\). More explicitly, each of the function
fields is a finite separable field extension of \(k(t)\). Choose
primitive elements and remove finitely many further values so that
their minimal polynomials describe the fibres. For each polynomial
the nonempty proper subsets of its geometric roots form a finite
\'etale cover of the remaining open. Transitivity of the generic Galois action on the roots rules
out components of degree one. A reducible
specialization gives a rational point on this auxiliary cover
above the parameter. These exceptional values form a thin set,
even when \(Y_i\) has a larger constant field. For infinitely many
\(t\in\PP^1(k)\)
the fibre of \(q\) is one point of degree \(e\), and the fibre of
each composite is one point of degree \(e\deg\pi_i>e\). Hence the
point of \(C\) has no lift over its residue field. Distinct values
of \(t\) give distinct points.

This second test thus contributes either no points or infinitely
many. Combining it with the first test proves the assertion.
\end{proof}

\subsection{Density degrees and isolated points}

For a geometrically integral curve, an infinite set of closed points
is Zariski dense. In the terminology of \cite{VirayVogt}, the
degrees occurring infinitely often form the density degree set.
The algorithm also gives a finite description with a finite list
of covers excluded.

\begin{corollary}\label{cor:density}
In the geometrically integral case of Theorem~\ref{thm:avoid}, let
\(g\) be the genus of \(C\) and let \(I\) be the gcd of the
degrees of all its closed points. If no connected component of a
cover has degree one, then, for every positive \(e\geq 2g\), there
are infinitely many points passing the lift tests exactly when
\(I\mid e\), and otherwise none. The integer \(I\) and the complete
density degree set with the lift tests imposed are computable.
\end{corollary}

\begin{proof}
Divisors with arbitrary integer coefficients have degrees precisely
in \(I\Z\). For \(e\geq 2g\) any line bundle of degree \(e\) has
at least two sections when \(e>0\), and is globally generated by
Riemann--Roch applied before and after subtracting a geometric
point. The moving-system argument therefore applies to every
positive multiple of \(I\) in this range. To compute \(I\), take
one closed point of degree \(n\) and choose \(t\) with \(tn\geq 2g\).
The least \(1\leq a\leq n\) for which \(S_{tn+a}(C/k)\) is nonempty
is \(I\), since \(I\mid n\). Apply Theorem~\ref{thm:avoid} in the
remaining finitely many degrees.
\end{proof}

With no covers this computes all sporadic points of \(C\), in
the sense of closed points \(x\) for which only finitely many
closed points have degree at most \(\deg_k x\). Indeed the least
density degree exists by Corollary~\ref{cor:density}. Precisely
the points of smaller degree are sporadic, and the algorithm
lists them in those finitely many degrees.

For the next result we use the notions of
\cite[Sections~4.3--4.4]{VirayVogt}. A closed point \(x\) of degree
\(e\) on \(C\) is isolated if \(h^0([x])=1\) and there is no
abelian subvariety \(B\subseteq J\) over \(k\) of positive
Mordell--Weil rank with \([x]+B\subseteq W_e(C)\).
The first condition is equivalent to absence of a degree-\(e\)
pencil through \(x\), by the fixed-part argument above.

\begin{corollary}\label{cor:isolated}
Given a smooth projective geometrically integral curve over a number
field one can compute the exact finite set of all its isolated
closed points. In particular the external inputs to
Theorem~\ref{thm:cosets} suffice for
\cite[Conjecture~7.2]{GoelIsolated}.
\end{corollary}

\begin{proof}
Riemann--Roch bounds the degrees to be tested by \(g\). Write
\(W_e(C)(k)\) as the computed finite union of cosets. We claim that
a class \(w\) in this set lies on a translate \(w+B\) as in the
definition precisely when it belongs to at least one of the
infinite cosets in this particular decomposition.

If a coset containing \(w\) is infinite, its direction group contains
a nontorsion point \(P\in J(k)\). The identity component of the
Zariski closure of \(\Z P\) is an abelian subvariety over \(k\).
It contains a nonzero multiple of \(P\) and its translate by \(w\)
lies in \(W_e(C)\) by closedness. Conversely, given \(B\) choose a
nontorsion \(P\in B(k)\). The integers \(m\) such that \(w+mP\)
belongs to any one coset form the empty set, a singleton, or a
residue class modulo a positive integer. These sets cover \(\Z\).
Some nonsingleton residue class must contain zero, since otherwise
multiples of the common modulus avoid all such classes and cannot
be covered by finitely many singletons. The corresponding coset is
infinite and contains \(w\), as claimed.

Removing all infinite cosets leaves a computable finite set. Retain
the classes with \(h^0=1\) represented by prime \(k\)-divisors using
the first test in Theorem~\ref{thm:avoid}. This yields exactly the
isolated points, including those lying on abelian translates whose
direction groups have rank zero.
\end{proof}

\section{Exact specialization of a finite torsor}\label{sec:spec}

Let \(U/k\) be a smooth integral separated curve of finite type and
let \(T\to U\) be a right torsor for a finite constant group \(G\).
Thus it is finite \'etale and \(G\) acts simply transitively on
each geometric fibre. We allow \(T\) to be disconnected. At a
point \(u\in U(F)\) the choice of \(t\) in the geometric fibre
defines a homomorphism by
\[
              \sigma t=t\rho_t(\sigma),\qquad \sigma\in G_F.
\]
Changing \(t\) conjugates the image. For a subgroup \(H\leq G\)
we seek the geometric values of \(u\) admitting image conjugate
to \(H\) over some \(F/k\) of degree \(d\). We also treat the
additional requirement \(F=k(u)\), where \(k(u)\) is the minimal
field of definition of the chosen geometric point.

\begin{lemma}\label{lem:enlarge}
Given a finite extension \(B/L\) of number fields and \(r\geq1\)
one can find a degree-\(r\) extension of \(L\) linearly disjoint
from \(B\) over \(L\).
\end{lemma}
\begin{proof}
Choose a finite place of \(L\) unramified in the normal closure
of \(B/L\), and an element of \(L\) of valuation one there. The
polynomial \(X^r\) minus this element is Eisenstein over \(L\)
and at a place of the normal closure above it. Adjoining a root
therefore gives the required extension.
\end{proof}

\begin{theorem}\label{thm:spec}
For given \(T,U,G,H,d\) the set of geometric values above is
effectively either infinite or a computable finite list. This
holds also with \(F=k(u)\). In each version the degree sets for
nonemptiness and for infinitude are effectively eventually
periodic, with identical tails for all four sets.
\end{theorem}

\subsection{Passage to a quotient}
Use the finite \'etale curve \(X=T/H\) over \(U\) and the maps
\begin{equation}\label{eq:subcovers}
        T/H'\longrightarrow X\qquad(H'<H).
\end{equation}
One could use representatives of the maximal proper subgroups
up to \(H\)-conjugacy. All quotients are computable. On affine
opens of the base compute invariant subalgebras in the finite
algebras by averaging, then glue by localization. Their formation
commutes with base change. On geometric fibres they are the
ordinary orbit sets, so the maps in \eqref{eq:subcovers} are
finite \'etale. Use the restrictions of these maps on each
connected component of \(X\).

\begin{lemma}\label{lem:exact}
For the unrestricted field problem, the required geometric values
are precisely all geometric images in \(U\) of closed points \(x\)
on \(X\) such that
\[
  e=\deg_k x\mid d,\qquad
  x\text{ has no lift over }\kappa(x)\text{ in \eqref{eq:subcovers}}.
\]
For the problem with \(F=k(u)\) one must in addition have
\(e=d\) and \(\kappa(x)=\kappa(u)\) for the underlying closed
point \(u\) of \(U\).
\end{lemma}
\begin{proof}
For a chosen geometric point over \(x\) write it as \(tH\).
Over its field of definition \(L=\kappa(x)\), the orbit \(tH\)
is stable, so \(\rho_t(G_L)\leq H\). A lift to \(T/H'\) over
\(L\) is exactly a fixed coset \(thH'\) with \(h\in H\), or
\(h^{-1}\rho_t(G_L)h\leq H'\). Thus avoidance is equivalent to
equality with \(H\).

If the image over \(F\) is conjugate to \(H\), choose \(t\)
so it equals \(H\). Then \(tH\) is defined over \(F\), giving
\(k(u)\subseteq L\subseteq F\). Over \(L\) the image contains
that over \(F\) and is contained in \(H\), proving necessity.
Conversely, from an avoiding \(x\), apply Lemma~\ref{lem:enlarge}
over \(L\) with \(r=d/e\) and \(B\) the splitting field of the
geometric fibre of \(T\) at \(u\) over \(L\). Restriction preserves
its Galois action and hence the image. In the additional version
take \(F=L=k(u)\). This proves both equivalences.
\end{proof}

For unrestricted fields, Theorem~\ref{thm:avoid} now suffices for
the finitely many \(e\mid d\). Projection is finite, so an infinite
answer remains infinite. In the finite case project the list and
take all \(k\)-conjugates. In particular one cannot impose
\(\deg_k u=d\) in the unrestricted problem.

\subsection{Requiring the base value to generate the field}

We give the extra argument needed to impose equality of residue
fields. Let \(D\) be a connected component of \(X\) with map
\(p:D\to U\), let \(l\) be its field of constants, and put
\(f=[l:k]\). Write \(C/l\) for its smooth projective completion
over the constants. Suppose \(d=fn\), since otherwise the
component contributes nothing. Let \(L/k\) be finite Galois
containing all conjugates of \(l\) and a field of definition of
a geometric point of \(C\) over the chosen \(l\). Write \(C_\tau\)
for \(C\) after extension via \(\tau:l\hookrightarrow L\).
On
\[
                 \prod_{\tau:l\hookrightarrow L}
                         \operatorname{Sym}^n C_\tau
\]
take the open condition \(\Omega\) that the divisors lie in the
respective open curves and that all \(fn\) entries, counted with
multiplicity, have pairwise distinct images in \(U_L\). This
condition is computable by excluding diagonals on ordered tuples
and descending by the finite symmetric group quotients. For a
closed point of \(D\) of degree \(n\) over \(l\), its tuple of
conjugate orbit divisors belongs to \(\Omega\) precisely when
its image in \(U\) has degree \(fn\) over \(k\). Indeed the
\(fn\) geometric conjugates map onto the geometric conjugates of
the image, with multiplicity the residue degree.

\begin{lemma}\label{lem:open}
The algorithm of Theorem~\ref{thm:avoid} over \(l\) on \(D\) can
be run with this extra open condition.
\end{lemma}
\begin{proof}
Choose \(P\in C(L)\) and, for each embedding \(\tau\), choose
one extension to an automorphism of \(L\). Use the conjugate origins
\(n[\tau P]\) in the translated Abel maps. Compute the
constructible image of \(\Omega\) under their product. Theorem
\ref{thm:cosets} on the product of the Jacobians over \(L\)
gives a Presburger test for membership of the tuple of conjugate
classes. Each tuple coordinate in these presentations is an
explicit affine map on Mordell--Weil coordinates by application
of the fixed automorphism to generators and translation, as in
Lemma~\ref{lem:effective-classes}. The test says exactly that
the product of complete linear systems meets \(\Omega\)
geometrically. For \(h^0=1\) there is only one possible tuple
of divisors, so this is the desired extra test.

For a moving, base-point-free class in \(S_n(C/l)\) passing the
test, choose a line bundle over \(l\) and an \(l\)-basis of its
space of sections. The conjugate tuples of \(l\)-rational sections
are Zariski dense in the product of the conjugate vector spaces.
In fact, expanding coefficients in a \(k\)-basis of \(l\) gives
a linear change of coordinates over \(L\) with invertible
embedding matrix, and affine space over \(k\) is dense. We may
therefore choose by search a first section whose conjugate
divisors satisfy \(\Omega\), and a second section avoiding its
zeros. In their pencil, with parameter \(t\) ranging over \(k\),
the conjugate tuple continues to satisfy \(\Omega\) outside a
finite set, as the same parameter is used in every factor and
the first tuple belongs to the open.

Apply Hilbert irreducibility over \(k\) to the composite
\(C\to\PP^1_l\to\PP^1_k\) and its composites with the completed
connected covers. Here \(C\) as a \(k\)-scheme is integral, the
degree of the first composite is \(fn\), and the argument of
Theorem~\ref{thm:avoid} applies unchanged to the function fields.
Remove the finitely many exceptional parameters just specified.
This yields infinitely many suitable points. The other exclusions
in the proof of that theorem still hold, including failure for
a nonempty fixed part or a degree-one component of a cover.
\end{proof}

\subsection{A computable tail}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:spec}]
The lemmas give the two fixed-degree algorithms. Discard every
component \(D_i\) of \(X\) on which any of the restricted covers
has a connected component of degree one. Write \(f_i\) for the
degree of its constant field over \(k\) on each remaining component,
and \(g_i,I_i\) for the genus and index of its completion over
that field, with index computed by Corollary~\ref{cor:density}.
Put
\[
       d_0=\max\big(\{1\}\cup\{f_i(2g_i+1)\}_i\big).
\]
For every \(d\ge d_0\), the criterion for each of the four sets is
\begin{equation}\label{eq:tail}
                    f_i I_i\mid d\quad\text{for some }i .
\end{equation}
Necessity even in the unrestricted version follows from
Lemma~\ref{lem:exact} and divisibility of every degree on \(D_i\)
by \(f_i I_i\).

For sufficiency take \(n=d/f_i\). There is a divisor over the
constant field of degree \(n\) since \(I_i\mid n\). Its bundle is
very ample by \(n\geq 2g_i+1\), so has a moving base-point-free
system. The product of its conjugate systems meets \(\Omega\).
Indeed one may first avoid the boundary and repeated zeros, by
very ampleness and Bertini for curves. For a pair of distinct
geometric points on the disjoint union of the open conjugate
curves with equal image, requiring both in the tuple imposes
two independent linear conditions, by separation of points
in one factor or independence of two factors. The pairs vary
in dimension at most one since the maps on the opens are finite.
The union of these incidences thus has closure of codimension
at least one in the product of systems. This proves the required
nonemptiness. Lemma~\ref{lem:open} gives infinitely many points
even with the additional field condition, hence infinitely many
base values. Formula \eqref{eq:tail} and the finite tests below
\(d_0\) prove the theorem, with empty tail if no component survives.
\end{proof}

All assertions of infinitude allow production of arbitrarily
many distinct witnesses. Enumerate closed points, test the finite
fibres by factoring over the residue fields, and delete previously
seen base values. Lemma~\ref{lem:enlarge} supplies the requisite
extensions.

\section{Exact images at a prescribed finite level}\label{sec:finite}

We now prove Theorem~\ref{thm:finite}. The field of definition of
the curve is permitted to vary, and different twists at the same
\(j\) can have different images. We keep the action of all scalar
automorphisms in the calculation.

\subsection{The open line and the simultaneous sign}
Write \(G=G(N)\), \(Z=\{I,-I\}\subseteq G\) and \(\bar G=G/Z\).
In particular \(Z\) is trivial for \(N=1,2\). Over
\(U=\A^1_k\setminus\{0,1728\}\), put
\[
       v=\frac{j}{1728-j},\qquad
       \mathcal E_j:\quad y^2=x^3+3v x+2v .
\]
Here \(4(3v)^3+27(2v)^2=108v^2(v+1)\) is invertible on \(U\)
and \(1728v/(v+1)=j\). The scheme of ordered bases
\[
        T_N=\operatorname{Isom}_U\big((\Z/N\Z)^2,\mathcal E[N]\big)
\]
is a finite \'etale right \(G\)-torsor by precomposition.
One computes the kernel of multiplication by \(N\) and selects
the pairs on which every nonzero linear combination is nonzero.
This selects open and closed components of a finite \'etale
scheme. For \(N=1\) take the trivial torsor. In a chosen basis
the fibre action is exactly the torsion representation.
Consequently \(T_N/Z\) is a computable \(\bar G\)-torsor giving
its reduction modulo the simultaneous sign. At a composite level
one divides by the single subgroup \(Z\), even when the separate
prime powers admit independent scalar signs.

\begin{lemma}\label{lem:sign}
Let \(F/k\) be a number field extension, \(j\in U(F)\),
\(H\leq G\), and \(\bar H\) its image in \(\bar G\). There is a
curve over \(F\) with invariant \(j\) and image conjugate to \(H\)
exactly when the specialization of \(T_N/Z\) at \(j\) has image
conjugate to \(\bar H\).
\end{lemma}

\begin{proof}
All curves over \(F\) with this \(j\) are quadratic twists of
the displayed curve \cite[Chapter~X, Proposition~5.4]{Silverman}.
Twisting multiplies its representation by the corresponding scalar
character, proving necessity. For the converse lift a conjugating
element from \(\bar G\) and choose a basis so the representation
\(\rho\) has quotient image \(\bar H\). Its image lies in \(HZ\).
If \(Z=1\) we are done.

If \(H\) contains \(Z\), take a quadratic extension of \(F\)
disjoint from the splitting field of \(\rho\), by
Lemma~\ref{lem:enlarge}. The joint image of \(\rho\) and its
quadratic character is the direct product of their images.
Multiplying the two therefore gives image
\(\im(\rho)Z=H\). If \(H\cap Z=1\), the inverse of
\(H\to\bar H\) lifts the quotient representation to a
representation \(\rho_H\) with image \(H\). The pointwise ratio
\(\rho_H\rho^{-1}\) lies in \(Z\) and is a character by centrality.
The associated twist has precisely the required image, including
the case of the trivial character.
\end{proof}

Theorem~\ref{thm:spec} applied to \(T_N/Z\) now gives both
fixed-degree versions and the tail for every \(H\) on \(U\).
It imposes all the relations among primes, including the
cyclotomic restriction on the determinant, through the actual
fibre action.

\subsection{The two exceptional invariants}

For \(j=0\) use \(E_0:y^2=x^3+1\) and \(r=6\). For \(j=1728\)
use \(E_0:y^2=x^3+x\) and \(r=4\). In either case set
\[
 B=k(E_0[N],\mu_r),\qquad \Gamma=\Gal(B/k),\qquad
 \Delta=\mu_r\rtimes\Gamma ,
\]
where the action on roots of unity is the natural one. In a fixed
basis let \(\rho_0\) be the torsion action of \(\Gamma\) and
let \(\tau(\zeta)\) act on torsion by
\((x,y)\mapsto(\zeta^2 x,\zeta^3 y)\). The map
\[
         \Psi:\Delta\to G,\qquad
         (\zeta,\sigma)\longmapsto \tau(\zeta)\rho_0(\sigma)
\]
is a homomorphism by Galois equivariance. It can have a kernel.

\begin{proposition}\label{prop:exceptional}
For this invariant the complete list of finite images, up to
conjugacy, consists of \(\Psi(J)\) for the subgroups
\(J\leq\Delta\) with
\[
               [B^{P}:k]\mid d,\qquad P=\operatorname{pr}_\Gamma J .
\]
\end{proposition}

\begin{proof}
A short Weierstrass equation for any such curve is \(y^2=x^3+t\)
or \(y^2=x^3+tx\), respectively, with \(t\in F^\times\).
For \(\alpha^r=t\) use the isomorphism from \(E_0\) by scaling
the coordinates by \(\alpha^2,\alpha^3\). In the transported basis
the representation is \(\Psi\) composed with
\begin{equation}\label{eq:kummer}
       G_F\longrightarrow\Delta,\qquad
       \sigma\longmapsto(\sigma(\alpha)/\alpha,\sigma|_B).
\end{equation}
The projection \(P\) of this image has fixed field \(B\cap F\)
in \(B\), proving necessity.

Conversely fix \(J\), put \(L=B^P\), and write
\(J\cap\mu_r=\mu_b\), \(q=r/b\). In the quotient of
\(\mu_r\rtimes P\) by \(\mu_b\) identify the first factor with
\(\mu_q\) by \(\zeta\mapsto\zeta^b\). The image of \(J\) is the
graph of a cocycle \(\bar c:P\to\mu_q\), since projection is
bijective there. By Hilbert's Theorem~90 for \(B/L\), choose
\(\lambda\in B^\times\) with
\(\sigma(\lambda)/\lambda=\bar c(\sigma)\) for \(\sigma\in P\).
This is a linear system over \(L\), and \(\lambda^q\in L\).

Choose a finite place of \(L\) unramified in \(B\) at which
\(\lambda\) is a unit at every place above it. Take \(\pi\in L\)
of valuation one and a root \(\alpha^b=\lambda\pi\).
Then \(t=\alpha^r=(\lambda\pi)^q\in L^\times\) and
\([B(\alpha):B]=b\) by Eisenstein. The field \(B(\alpha)/L\)
is Galois, since \(B/L\) is Galois and \(B\) contains \(\mu_r\).
Over \(L\) the map \eqref{eq:kummer} has image inside \(J\)
by the condition on the \(b\)-th powers of its first coordinates.
Its kernel fixes exactly \(B(\alpha)\), so its image has order
\(b|P|=|J|\). This realizes \(J\) over \(L\). Use
Lemma~\ref{lem:enlarge} with \(B(\alpha)/L\) to reach degree
\(d/[L:k]\) over \(L\) while preserving the entire image.
\end{proof}

All these fields, actions and subgroup lists are finite computations.
For the version \(F=k(j)\) the two exceptional invariants can occur
only when \(d=1\), and the same test with \(d=1\) applies.

\subsection{Removing complex multiplication}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Enumerate subgroups up to conjugacy of \(G\), use
Lemma~\ref{lem:sign} and Theorem~\ref{thm:spec} on \(U\), and
adjoin the values from Proposition~\ref{prop:exceptional}.
Delete empty answers. For a fixed \(H\), each exceptional value
occurs on a computable finite union of sets of multiples of
positive integers, taking the union over \(J\) with \(\Psi(J)\)
conjugate to \(H\). These values do not affect infinitude.

For fixed \(d\), all \(j\) considered have absolute degree at most
\(d[k:\Q]\). There are only finitely many CM invariants of bounded
degree by the class number theorem for singular moduli, the class
number formula for orders and Heilbronn's theorem, as recalled
in \cite{CS}. Thus an infinite answer stays infinite on removing
CM. On a finite list discard CM values individually. They are
algebraic integers, and for algebraic integers one may use the
unconditional recognition algorithm \cite[Algorithm~2 and
Theorem~30]{CS}. No effective upper limit for the discriminants
of all singular moduli of bounded degree is needed.

For the non-CM version, \eqref{eq:tail} on \(U\) gives the same
tail for existence and infinitude. In the all-curves version take
the union for existence with the exceptional degree sets just
computed. A finite union of sets of multiples has period dividing
the least common multiple of the moduli, with period one for
the empty union. Compute the initial finite segment by the
fixed-degree tests. This proves all assertions.
\end{proof}

\begin{corollary}\label{cor:primitive}
Theorem~\ref{thm:finite} also holds if one requires \(F=k(j(E))\).
For fixed \(k,N,H\) the two degree sets in this version have
the same tail as the non-CM degree sets of Theorem~\ref{thm:finite}.
\end{corollary}
\begin{proof}
Use the additional version of Theorem~\ref{thm:spec}. Twists in
Lemma~\ref{lem:sign} are taken over the same field. The exceptional
invariants affect only degree one, and the CM removal argument
applies separately at each degree.
\end{proof}

\subsection{A membership test for infinite lists}

\begin{corollary}\label{cor:membership}
Fix \(j_0\in\kb\setminus\{0,1728\}\), put \(L=k(j_0)\) and
\(e=[L:k]\). Let \(K\leq\bar G\) be the image over \(L\) on
the fibre of \(T_N/Z\) at \(j_0\). For an image class \([H]\)
at level \(N\), this value occurs in degree \(d\) if and only if
there is a \(\bar G\)-conjugate \(J\) of \(\bar H\) with
\begin{equation}\label{eq:member}
                     J\leq K,\qquad e[K:J]\mid d.
\end{equation}
In the version requiring \(F=k(j_0)\) one needs \(e=d\)
and \(J=K\).
\end{corollary}
\begin{proof}
Fix a geometric frame modulo sign and let \(B/L\) be the
splitting field of this fibre. Its Galois group identifies with
\(K\) since the action by translations is faithful. Restriction
to \(F\supseteq L\) has image \(\Gal(B/(B\cap F))\). Hence
an image \(J\) requires \(B^J\subseteq F\), giving the asserted
divisibility. Conversely enlarge \(B^J\) by an extension of
degree \(d/(e[K:J])\) disjoint from \(B\) over \(B^J\) by
Lemma~\ref{lem:enlarge}. The quotient image remains \(J\).
Apply Lemma~\ref{lem:sign} to recover the prescribed image.
With \(F=L\) no extension is made and the quotient image is \(K\).
\end{proof}

In any positive case a curve and its field can be produced.
For an infinite list, enumerate the avoiding closed points as in
Section~\ref{sec:spec}, skipping CM values when required. For
a given qualifying invariant one may use the constructions in
the proofs, or enumerate number fields and nonsingular equations
with that invariant and compute the image by the splitting field
of the torsion points. This search is used only after existence
has been decided.

\section{A stopping rule for simultaneous images}\label{sec:joint}

For \(m\geq1\) set
\[
 N_m=\prod_{\ell\in S}\ell^m,\qquad
 U_{\ell,m}=1+\ell^m M_2(\Z_\ell),\qquad
 U_m=\ker\pi_{N_m}=\prod_{\ell\in S}U_{\ell,m}.
\]
We use two results of Bourdon, Ejder, Liu, Odumodu and Viray.
By \cite[Proposition~6.1(1)]{BELOV}, for any fixed absolute
degree bound \(D\) and finite \(S\) there exists an \(S\)-supported
level whose kernel is contained in every simultaneous image for
non-CM curves over fields of absolute degree at most \(D\).
By \cite[Proposition~3.5]{BELOV}, for \(m\geq2\) a closed subgroup
of \(\GL_2(\Z_\ell)\) whose reduction modulo \(\ell^{m+1}\)
contains the kernel of reduction to level \(\ell^m\) contains
\(U_{\ell,m}\). The threshold used here works also for \(\ell=2\).

\begin{lemma}\label{lem:lift}
Let \(H\) be a closed subgroup of \(G_S\) and \(m\geq2\).
Then
\[
 U_m\subseteq H
 \quad\Longleftrightarrow\quad
 \ker\big(G(N_{m+1})\to G(N_m)\big)
       \subseteq \pi_{N_{m+1}}(H).
\]
\end{lemma}
\begin{proof}
Necessity follows by reduction. Conversely put \(K=H\cap U_m\).
Every element on the left of the finite containment lifts to
an element of \(H\) which automatically reduces to the identity
modulo \(N_m\), so \(K\) maps onto \(U_m/U_{m+1}\).
Its projection \(K_\ell\) into \(U_{\ell,m}\) is compact and
closed and meets the single-prime hypothesis above. Hence
\(K_\ell=U_{\ell,m}\).

We justify the passage back to the product. For \(a\in K\)
and fixed \(\ell\in S\), take positive integers \(b_t\) congruent
to one modulo \(\ell^t\) and to zero modulo \(p^t\) for every
\(p\in S\setminus\{\ell\}\). Each \(U_{p,m}\) is pro-\(p\),
as its successive congruence quotients are \(p\)-groups and their
kernels form a neighbourhood basis. In every finite congruence
quotient the powers \(a^{b_t}\) therefore eventually agree with
the tuple equal to \(a_\ell\) at \(\ell\) and the identity elsewhere.
By closedness that tuple belongs to \(K\). Multiplication gives
\(K=\prod_\ell K_\ell=U_m\). This argument uses the projections
of \(H\cap U_m\), which can be smaller than the intersections
of the projections of \(H\) with the local kernels.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
For \(m=2,3,\ldots\), run Theorem~\ref{thm:finite} at level
\(N_{m+1}\) with the non-CM restriction. Stop if every realized
class \(J\) satisfies
\begin{equation}\label{eq:stop}
       \ker\big(G(N_{m+1})\to G(N_m)\big)\subseteq J.
\end{equation}
This is invariant under conjugation. With \(D=d[k:\Q]\), the
uniform level theorem implies that every image contains \(U_m\)
for all sufficiently large \(m\). Thus a successful test is
eventually reached. Conversely the finite classification is exact,
so at any successful test Lemma~\ref{lem:lift} proves that every
image contains \(U_m\).

Put \(M=N_m\) at the stopping time. Reduce each returned class
to a subgroup \(J_M\leq G(M)\) and return
\(\pi_M^{-1}(J_M)\), combining the \(j\)-lists for conjugate
outputs. Every realizing curve at level \(N_{m+1}\) has this
simultaneous image since its image contains the kernel at \(M\).
Every simultaneous image is covered since it has a reduction
at \(N_{m+1}\). Reduction \(G_S\to G(M)\) is surjective by lifting
invertible matrices locally, so conjugation at level \(M\) lifts
to conjugation in \(G_S\). The lists are therefore exact.

For minimality, test all \(a\mid M\), retaining \(a\) when
\(\ker(G(M)\to G(a))\) is contained in every \(J_M\). For any
two \(S\)-supported positive integers \(a,b\) we have
\[
          \ker\pi_{\gcd(a,b)}=(\ker\pi_a)(\ker\pi_b).
\]
Indeed the local kernels are nested, with exponent zero
corresponding to the full local group. Common levels are thus
closed under gcd. If \(b\) is any common level, then \(\gcd(M,b)\)
was tested and retained. The gcd of all retained levels is itself
a common level and divides every common level. The same procedure
works for an individual class. Reducing the presentations to
these levels preserves their inverse images. Finally each index
is \(|G(M)|/|J_M|\), giving the asserted maximum.
\end{proof}

\begin{corollary}\label{cor:jointprimitive}
Theorem~\ref{thm:joint} holds also with \(F=k(j(E))\).
\end{corollary}
\begin{proof}
Use Corollary~\ref{cor:primitive} at each finite step. The
qualitative common level for the larger family remains valid
on this subfamily. There are infinitely many degree-\(d\)
geometric values over \(k\), for example translates by elements
of \(k\) of a primitive element of a degree-\(d\) extension.
Only finitely many are CM.
\end{proof}

\begin{example}\label{ex:joint}
To see the significance of a joint test, at primes \(3,5\)
take the subgroup on which the two quadratic characters of the
respective determinants modulo \(3\) and \(5\) have equal value.
It has full projections and index two in the product, since each
character is surjective. Passing from a joint image to its two
projections would lose this condition. This is a group-theoretic
illustration, with no realization assumption.
\end{example}

\section{Classifying the full torsion subgroup}\label{sec:tors}

\begin{proof}[Proof of Theorem~\ref{thm:torsion}]
Let \(D=d[k:\Q]\) and choose the integers
\[
       B_D=129(5^D-1)(3D)^6,\qquad
       N=\lcm(1,2,\ldots,B_D).
\]
By Parent's prime-power bounds \cite[Th\'eor\`eme~1.2]{Parent},
also displayed in \cite[(3.1)]{vL}, every prime power occurring
as the order of a point on any curve in the problem is at most
\(B_D\). For a torsion point of order \(a\), each exact prime
power dividing \(a\) occurs as the order of a multiple of the
point. Hence \(a\mid N\). In particular every rational torsion
point is accounted for at this one finite level, also for CM curves.

Run Theorem~\ref{thm:finite} at \(N\). For each realized subgroup
\(H\le G(N)\) compute by finite linear algebra the abstract group
\begin{equation}\label{eq:tors}
           T_H=\big((\Z/N\Z)^2\big)^H
                =\bigcap_{h\in H}\ker(h-I).
\end{equation}
Any curve giving that class satisfies
\(E(F)_{\tors}=E[N](F)\simeq T_H\). Conversely each output class
has a realizing curve. Group the outputs by the invariant factors
of \(T_H\) and take the union of the \(j\)-lists in each group.
A finite union is infinite exactly when one constituent is
infinite. This computes both required sets and all finite lists,
in either the unrestricted or the non-CM version.

For a prescribed simultaneous image \(H_0=\pi_a^{-1}(J_0)\)
in \(G_S\) in the non-CM version, put
\(S'=S\cup\{p:p\mid N\}\). Use Theorem~\ref{thm:joint} for \(S'\)
and let \(M\) be the resulting common level. Express all groups
at the common multiple \(b=\lcm(M,N,a)\) by taking full inverse
images in \(G(b)\). Put \(b_S=\prod_{p\in S}p^{v_p(b)}\).
Project each such finite group to \(G(b_S)\) and test conjugacy
there with the inverse image of \(J_0\). This is the correct
test since the projected infinite group contains the kernel at
\(b_S\), and finite conjugations lift. For the retained classes
reduce the same group at \(b\) to \(G(N)\) and apply
\eqref{eq:tors}. Each filtering step concerns an
entire simultaneous class, so the torsion and prescribed image
are realized by the same curve over the same field.
\end{proof}

Using Corollaries~\ref{cor:primitive} and \ref{cor:jointprimitive}
likewise computes all the torsion outputs under \(F=k(j(E))\).
The size of \(N\) in this proof illustrates the distinction between
termination and practical computation. The proof gives a single
algorithm for all input degrees. It does not require first making
tables of the possible degrees of torsion points.

\begin{corollary}\label{cor:pointwise}
For any output class of Theorems~\ref{thm:joint}--\ref{thm:torsion},
including a torsion group with a prescribed simultaneous image,
membership of an individual \(j_0\in\kb\) is decidable even for
an infinite \(j\)-list. In the affirmative case a realizing field
and equation are computable.
\end{corollary}
\begin{proof}
Retain, with each answer, the finite classes used in the
classification before grouping. For a simultaneous image keep
the successful level in \eqref{eq:stop}, and for the combined
problem keep the corresponding classes for \(S'\). Every non-CM
witness for one of these finite classes has the required infinite
image by Lemma~\ref{lem:lift}. Test CM when the restriction is
in force. For each constituent apply \eqref{eq:member} or
Proposition~\ref{prop:exceptional}. A successful test supplies a
realizing curve as in Section~\ref{sec:finite}, and a finite
union of these tests is decisive.
\end{proof}

\subsection{A small finite-level example}

\begin{proposition}\label{prop:two}
For every \(k,d\), all four conjugacy classes of subgroups of
\(G(2)\simeq S_3\) occur for infinitely many non-CM \(j\)-values
over degree-\(d\) extensions of \(k\). In fact one may fix any
one such extension \(F\).
\end{proposition}
\begin{proof}
Realize the four actions on three letters by cubic \'etale
\(F\)-algebras. Take \(F^3\), the product of \(F\) with a quadratic
extension, a cyclic cubic field, and a non-Galois cubic field
with normal closure of group \(S_3\). For the cyclic example choose
a rational prime congruent to one modulo three unramified in
\(F\), using Dirichlet's theorem. The cubic subfield of the
corresponding prime cyclotomic field is totally ramified there,
so its intersection with \(F\) is \(\Q\). For the last example
use Hilbert irreducibility on \(X^3-X-t\) and
\(Y^2-(4-27t^2)\) simultaneously. The first is irreducible over
\(F(t)\) by the degree-three map \(X\mapsto X^3-X\), and the
second by the simple zeros of the discriminant. The specialized
cubic is irreducible with nonsquare discriminant.

In any chosen algebra, generators form a nonempty open in affine
three-space. Over an algebraic closure their three coordinates
are pairwise distinct. For a generator with characteristic
polynomial \(f\), the curve \(y^2=f(x)\) has nonzero two-torsion
points permuted exactly as these three coordinates. The invariant
is nonconstant on this open, since over an algebraic closure one
can take the three roots \(0,1,\lambda\), giving
\[
          j=256\frac{(1-\lambda+\lambda^2)^3}
                          {\lambda^2(1-\lambda)^2}.
\]
The \(F\)-points are Zariski dense, so the set of values is
infinite. Removing the finitely many CM values of bounded degree
proves the assertion.
\end{proof}

\begin{center}
\begin{tabular}{lcc}
\hline
Image on \(E[2]\) & Fixed nonzero points & \(E(F)[2]\)\\
\hline
Trivial & \(3\) & \((\Z/2\Z)^2\)\\
Order two & \(1\) & \(\Z/2\Z\)\\
Order three & \(0\) & \(0\)\\
\(S_3\) & \(0\) & \(0\)\\
\hline
\end{tabular}
\end{center}

Thus even at level two, two distinct images yield the same fixed
subgroup. The table records only the subgroup killed by two.
The use of a uniform annihilator in \eqref{eq:tors} is what
excludes additional rational torsion at other levels.

\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\small
\setlength{\itemsep}{4pt plus 1pt minus 1pt}

\bibitem{BELOV}
A.~Bourdon, \"O.~Ejder, Y.~Liu, F.~Odumodu and B.~Viray,
\emph{On the level of modular curves that give rise to isolated
\(j\)-invariants}, \href{https://arxiv.org/abs/1808.04520}{arXiv:1808.04520}.

\bibitem{CS}
J.~E.~Cremona and A.~V.~Sutherland,
\emph{Computing the endomorphism ring of an elliptic curve over
a number field}, \href{https://arxiv.org/abs/2301.11169}{arXiv:2301.11169}.

\bibitem{EFS}
D.~Eisenbud, G.~Fl{\o}ystad and F.-O.~Schreyer,
\emph{Sheaf cohomology and free resolutions over exterior algebras},
Trans.\ Amer.\ Math.\ Soc.\ \textbf{355} (2003), 4397--4426.

\bibitem{GoelDM}
D.~Goel, \emph{The dynamical Mordell--Lang conjecture is decidable
for abelian varieties and curves under split polynomials, and
undecidable for 9 commuting unipotent maps},
\href{https://hexagonmath.org/pdf/2612.00876v2}{Hexagon 2612.00876v2} (2026).

\bibitem{GoelIsolated}
D.~Goel, \emph{Rank-free uniform boundedness and explicit effective
heights in every degree: isolated points on curves, symmetric-power
Mordell--Lang, and Bombieri--Lang},
\href{https://hexagonmath.org/pdf/2612.00905v2}{Hexagon 2612.00905v2} (2026).

\bibitem{GoelB}
D.~Goel, \emph{Effective uniform bounds and sporadic-point enumeration
for Mazur's (1977) Program B},
\href{https://hexagonmath.org/pdf/2612.01096v1}{Hexagon 2612.01096v1} (2026).

\bibitem{GoelML}
D.~Goel, \emph{The Skolem problem is decidable in every finitely
generated commutative ring},
\href{https://hexagonmath.org/pdf/2612.01979v2}{Hexagon 2612.01979v2} (2026).

\bibitem{GJN}
E.~Gonz\'alez-Jim\'enez and F.~Najman, \emph{An algorithm for
determining torsion growth of elliptic curves},
\href{https://arxiv.org/abs/1904.07071}{arXiv:1904.07071}.

\bibitem{GP}
G.-M.~Greuel and G.~Pfister, \emph{A Singular Introduction to
Commutative Algebra}, second ed., Springer, 2008.

\bibitem{KweonVenkatesh}
H.~J.~Kweon and M.~Venkatesh, \emph{Computing Picard schemes},
\href{https://arxiv.org/abs/2601.16505}{arXiv:2601.16505} (2026).

\bibitem{MazurB}
B.~Mazur, \emph{Rational points on modular curves},
in \emph{Modular Functions of One Variable V}, Lecture Notes
in Math.\ \textbf{601}, Springer, 1977, 107--148.

\bibitem{Merel}
L.~Merel, \emph{Bornes pour la torsion des courbes elliptiques
sur les corps de nombres}, Invent.\ Math.\ \textbf{124} (1996),
437--449.

\bibitem{Mumford}
D.~Mumford, \emph{Abelian Varieties}, Tata Institute of Fundamental
Research Studies in Mathematics, vol.~5, Oxford University Press, 1970.

\bibitem{Najman10}
F.~Najman, \emph{Torsion of elliptic curves over number fields
of degree 10},
\href{https://hexagonmath.org/pdf/2611.00234v2}{Hexagon 2611.00234v2} (2026).

\bibitem{NajmanPoints}
F.~Najman, \emph{Isolated and sporadic points on \(X_1(N)\) and
\(X_0(N)\)},
\href{https://hexagonmath.org/pdf/2611.00884v2}{Hexagon 2611.00884v2} (2026).

\bibitem{OAI-Vojta}
OpenAI, \emph{\OAI{Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026}{Vojta's conjecture and strong Bombieri--Lang}},
preprint, 11 December 2026, Theorem~A.
The version cited is fixed at
\href{https://github.com/openai/math/commit/25d68c071b4859f800ddbe07a3d51f37830104d2}{openai/math, commit \texttt{25d68c0}}.

\bibitem{OAI-Sha}
OpenAI, \emph{\OAI{Finiteness-of-Tate-Shafarevich-groups-of-abelian-varieties-over-number-fields-December-19-2026}{Finiteness of Tate--Shafarevich groups of abelian varieties over number fields}},
preprint, 19 December 2026, Theorem~1.1 and the corollary on
stabilization in finite descent. Same repository version as
\cite{OAI-Vojta}.

\bibitem{Parent}
P.~Parent, \emph{Bornes effectives pour la torsion des courbes
elliptiques sur les corps de nombres},
\href{https://doi.org/10.1515/crll.1999.506.85}{J.~Reine Angew.\
Math.\ \textbf{506} (1999), 85--116}.

\bibitem{PoonenMW}
B.~Poonen, \emph{\href{https://math.mit.edu/~poonen/f01/weakmw.pdf}{The Selmer group, the Shafarevich--Tate group, and the weak
Mordell--Weil theorem}}, lecture notes, Section~9.

\bibitem{PTvL}
B.~Poonen, D.~Testa and R.~van Luijk,
\emph{\href{https://math.mit.edu/~poonen/papers/compute_ns.pdf}{Computing N\'eron--Severi groups and cycle class groups}},
Compos.\ Math.\ \textbf{151} (2015), 713--734.

\bibitem{Presburger}
M.~Presburger, \emph{\"Uber die Vollst\"andigkeit eines gewissen
Systems der Arithmetik ganzer Zahlen, in welchem die Addition als
einzige Operation hervortritt}, Comptes rendus du I\textsuperscript{er}
Congr\`es des Math\'ematiciens des Pays Slaves, Warsaw, 1929,
92--101, 395.

\bibitem{RSZB}
J.~Rouse, A.~V.~Sutherland and D.~Zureick-Brown,
\emph{\(\ell\)-adic images of Galois for elliptic curves over
\(\Q\)}, with an appendix by J.~Voight,
\href{https://arxiv.org/abs/2106.11141}{arXiv:2106.11141}.

\bibitem{SerreHilbert}
J.-P.~Serre, \emph{Topics in Galois Theory}, second ed.,
Research Notes in Mathematics, vol.~1, A K Peters, 2008.

\bibitem{Silverman}
J.~H.~Silverman, \emph{The Arithmetic of Elliptic Curves}, second
ed., Graduate Texts in Mathematics, vol.~106, Springer, 2009.

\bibitem{Ueno}
K.~Ueno, \emph{Classification Theory of Algebraic Varieties and
Compact Complex Spaces}, Lecture Notes in Math.\ \textbf{439},
Springer, 1975.

\bibitem{vL}
R.~van Luijk, \emph{Density of rational points on elliptic surfaces},
\href{https://www.impan.pl/shop/en/publication/transaction/download/product/82926}{Acta Arith.\ \textbf{156} (2012), 189--199}.

\bibitem{VirayVogt}
B.~Viray and I.~Vogt, \emph{Isolated and parameterized points on curves},
\href{https://doi.org/10.2140/ent.2026.5.1}{Essential Number Theory
\textbf{5} (2026), no.~1, 1--47}.
\end{thebibliography}
\end{document}